\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}
\newcommand{\cut}{\operatorname{cut}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\va}{\mathbf{a}}

\title{The number of smooth words over two odd letters}
\author{Johnny Paglino}
\thanks{Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}

\begin{document}

\begin{abstract}
A finite word over $\{a,b\}$ is smooth if taking run lengths, with a rule for the
two end runs, can be repeated until the empty word is reached. Let $p(n)$ be the number of
smooth words of length $n$. Cassaigne and Henry state for every such alphabet a conjecture of Sing: $p(n)$ has
exact order $n^\rho$ with $\rho=\log(a+b)/\log((a+b)/2)$. For $\{3,5\}$ its failure was
reported by He. We prove that it fails whenever $a$ and $b$ are both odd. In that case $p(n)$ has exact order $n^{1+d}$, where $d$ is
the zero of a limit function and $1+d>\rho$. We also give an explicit lower
bound; over $\{1,3\}$, where $\rho=2$, it is $p(n)\ge n^{2.0025}/130$ for every
$n\ge1$. The proof rests on one cited result, the two-sided estimate of
$p(n)$ by the lengths of bispecial words due to Cassaigne and Henry (European J. Combin.,
2027). The rest is self-contained and uses no computation.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Definitions}
Let $A=\{a,b\}$ with integers $1\le a<b$. The alphabet is \emph{odd} if $a$ and $b$ are
odd, \emph{even} if both are even, and \emph{mixed} otherwise. A \emph{run} of a word is
a maximal block of equal letters. We write $\eps$ for the empty word and $\abs w$ for the
length of $w$. All logarithms are natural. We write $f\asymp g$ if $f/g$ stays between two positive
constants, which may depend on the alphabet.

A word $w$ over $A$ with run lengths $p_1,\dots,p_r$ is \emph{derivable} if
$p_2,\dots,p_{r-1}\in A$ and $1\le p_1,p_r\le b$. Its derivative is then
\[
  D(w)=\cut(p_1)\,p_2\cdots p_{r-1}\,\cut(p_r),\qquad
  \cut(p)=\begin{cases}\eps&\text{if }p\le a,\\ b&\text{if }a<p\le b.\end{cases}
\]
For one run $D(w)=\cut(p_1)$, and $D(\eps)=\eps$. A word is \emph{smooth} if it can be derived
infinitely often. Since $D$ shortens every nonempty word, this means that it can be derived
down to $\eps$. These are Definitions~1.11 and~1.13 of Cassaigne and Henry~\cite{CH}. Let $p(n)$ be the
number of smooth words of length $n$. By \cite[Theorem~1.30]{CH} the smooth words are
exactly the factors of the infinite smooth sequences over $A$, so $p$ is the factor
complexity of the set of these sequences.

\begin{conjecture}[Cassaigne and Henry {\cite[Conjecture~1.19]{CH}}, following Sing {\cite[Section~7]{Sing}}]
Over a binary alphabet $A=\{a,b\}$,
\[
  p(n)=\Theta(n^\rho),\qquad\rho=\frac{\log(a+b)}{\log\frac{a+b}2}.
\]
\end{conjecture}

Throughout,
\[
  m=\frac{a+b}2,\qquad c=\frac{2a}{m-1},\qquad \Delta=\frac{\log2}{\log m}.
\]
Then $\rho=1+\Delta$ and $2a+c=mc$.

\subsection{Results}
For a word $w$ over $A$ and $q\in A$ let $P_q(w)$ be the word with run lengths
$a,w_1,\dots,w_{\abs w},a$, in this order, whose last run has the letter $q$. For $k\ge0$ let
$\T_k$ be the set of the words $P_{q_k}\cdots P_{q_1}(\eps)$ with $q_1,\dots,q_k\in A$. It has
$2^k$ elements (Section~\ref{sec:tree}). The proofs of both theorems use an estimate of Cassaigne and
Henry, \cite[Proposition~3.13]{CH}, which is quoted in full in~\eqref{eq:CHintro} and as
Proposition~\ref{prop:CH}.

\begin{theorem}[exact order; uses Proposition~\ref{prop:CH}]\label{thm:order}
Let $a<b$ be odd.

\textup{(a)} For every $s\ge0$ the limit
\[
  \varphi(s)=\lim_{k\to\infty}\frac1k\log\sum_{w\in\T_k}(\abs w+2)^{-s}
\]
exists. The function $\varphi$ is continuous and strictly decreasing, $\varphi(0)=\log2$, and
$\varphi(s)\to-\infty$ as $s\to\infty$. So there is a unique $d>0$ with $\varphi(d)=0$.

\textup{(b)} $p(n)\asymp n^{1+d}$ for $n\ge1$.

\textup{(c)} $1+d>\rho$. So the Conjecture fails over every odd alphabet.
\end{theorem}

\begin{theorem}[explicit lower bound; uses Proposition~\ref{prop:CH}]\label{thm:lower}
Let $a<b$ be odd. Put
\[
  \kappa_0=\frac{(b-a)^2}{4m(b+1)^2},\qquad
  \theta=\frac m2\Bigl(1+\sqrt{1-\kappa_0^2}\Bigr),\qquad t=\frac{\log2}{\log\theta}.
\]
Then $t>\Delta$, and
\[
  p(n)\ge C\,n^{1+t}\quad\text{for every }n\ge1,\qquad C=\frac1{4(8cm^2)^t}.
\]
Hence $p(n)/n^\rho\to\infty$. Over $\{1,3\}$, where $\rho=2$,
\[
  p(n)\ge\frac{n^{2.0025}}{130}\quad\text{for every }n\ge1.
\]
\end{theorem}

\subsection{What the proofs rest on}\label{sec:rests}
Both theorems use one result that we quote without proof: the estimate
\begin{equation}\label{eq:CHintro}
  1+n+\sum_{w}\max(0,n-\abs w-1)\ \le\ p(n)\ \le\ 1+n+3\sum_{w}\max(0,n-\abs w-1),
\end{equation}
for $n\ge0$, where both sums are over all $w\in\bigcup_k\T_k$. This is
\cite[Proposition~3.13]{CH}, stated below as Proposition~\ref{prop:CH}. The paper~\cite{CH}
has appeared in the European Journal of Combinatorics, a refereed journal; we have read
the arXiv version~7 and quote its numbers. (In version~6 the same statement is
Proposition~3.12.) Theorem~\ref{thm:lower}, and with it the failure of the Conjecture, needs only
the left inequality in~\eqref{eq:CHintro}. Theorem~\ref{thm:order} needs both. Everything else is proved here.
The formal proof described in Section~\ref{sec:availability} proves the estimate too.

\subsection{History and earlier work}
Dekking~\cite{Dekking} introduced smooth words over $\{1,2\}$ in the study of the Kolakoski sequence and
bounded their number by two powers of $n$. The exact order $n^{\log3/\log(3/2)}$ is conjectured there for the factors of
the Kolakoski sequence. Weakley~\cite{Weakley} began the study of the bispecial smooth words over
$\{1,2\}$. Sing~\cite{Sing} carried Dekking's bounds over to two general letters and stated the
Conjecture; \cite{CH} attribute it to Sing's diploma thesis of 2002, which we have not seen. The rule for the
derivative in~\cite{Sing} differs from $D$ only for single runs whose length lies strictly
between $a$ and $b$. These words are smooth under both rules, so the smooth words are the same.

Cassaigne and Henry~\cite{CH} prove the lower bound $p(n)=\Omega(n^\rho)$ over every
binary alphabet (Theorem~1.31) and the upper bound $O(n^\rho)$ over even alphabets, so there the
Conjecture is a theorem (Corollary~1.33). For odd alphabets they prove an upper bound with a larger
exponent (Theorem~1.32(iii)), and they note that the upper bound of the Conjecture is unproven over odd and
mixed alphabets (Remark~1.34). The same results over even and odd alphabets are in Henry's thesis~\cite{Henry}. The Conjecture is stated again,
for every binary alphabet, in~\cite[Conjecture~1.18]{CH2}. The tree of the words in $\T_k$, the
estimate~\eqref{eq:CHintro}, and the average length of the words of $\T_k$ are theirs. They also
observe that over odd alphabets the shortest and the longest words of $\T_k$ grow at
different exponential rates (Remark~4.7).

One earlier remark should be mentioned. In versions~1 and~2 of the arXiv preprint of~\cite{CH},
Remark~1.25 names a conjecture on letter frequencies together with the Conjecture above, and says that
``these conjectures fail over odd alphabets''. The reason given there concerns letter
frequencies only, and no other exponent is claimed. From version~3 on, the sentence speaks only of the
conjecture on letter frequencies, and later versions replace the remark.

\emph{The result of He.} On 10 December 2026, before the first version of our note
(Section~\ref{sec:availability}), He~\cite{He} reported that $p(n)/n^{3/2}$ is unbounded over $\{3,5\}$, where
$\rho=3/2$. The public abstract uses the case $\{3,5\}$ of the recursion with signs (Lemma~\ref{lem:recursion}) and a
growing moment of the lengths with the power $-1/2$. So the failure of the Conjecture over one odd alphabet, and this
method for it, are due to He. We learned of this work only after our note was public. The record is no longer available at Zenodo (27 December 2026), and we have not seen its full text;
according to an AI referee who read the abstract in the DataCite entry of the DOI, it does not claim a larger exponent or an exact order.
Over $\{1,2\}$, Correia~\cite{Correia} used the sum of the powers $-2$ of the lengths in the same tree for an upper bound.

To our knowledge, the following is new: the failure for every odd alphabet, the explicit lower bound with
an exponent larger than $\rho$ in Theorem~\ref{thm:lower}, and the exact order in Theorem~\ref{thm:order}. Our search of the
literature was not exhaustive.

The tools are standard. Limits like $\varphi$ are pressure functions of matrix products.
Feng and Lau~\cite{FL} treat products of positive matrices for all real powers, and of nonnegative
matrices, under an irreducibility condition, for positive powers; for negative powers they show, under a
condition of the same kind, that the limit exists (Proposition~4.4). De Leo~\cite{DeLeo} shows for certain
matrix semigroups that the number $N(r)$ of products of norm at most $r$ satisfies
$\log N(r)/\log r\to s$, where $s$ is the critical exponent, and asks when $N(r)\asymp r^s$
(Theorem~3 and Open Question~1). In Section~\ref{sec:order} the power is negative, the
matrices have zero entries, and for $a=1$ one coordinate of the starting vector vanishes. We did
not find this case in the literature, so we give a direct proof.

\subsection{What the theorems do not give}
The number $d$ is defined by a limit, and we have no closed formula for it. We do not show that
$p(n)/n^{1+d}$ converges. The proofs need all run lengths to be odd. Over mixed alphabets, in particular over $\{1,2\}$,
the Conjecture stays open, and the theorems say nothing about the Kolakoski sequence. Finally, $p(n)$
counts the factors of all smooth sequences together. A single smooth sequence can have far fewer
factors: over $\{1,3\}$ every smooth sequence has linear complexity~\cite[Corollary~1.39]{CH2}.

\subsection{Idea of the proof}\label{sec:idea}
By~\eqref{eq:CHintro} the size of $p(n)$ is decided by the number of words of length less than
$n$ in the binary tree with levels $\T_0,\T_1,\dots$. The average length in $\T_k$ is about $c\,m^k$, and the exponent
$\rho$ is what one gets if all lengths in $\T_k$ are close to the average. Over even alphabets they are all equal. Over
odd alphabets fix the first $k-1$ choices. Then the length is multiplied, from level $k$ to level $k+1$, by about $m(1+\kappa)$ for one
half of the remaining choices and by about $m(1-\kappa)$ for the other half, where
$\kappa$ is bounded away from $0$ (Section~\ref{sec:recursion}). So for large $k$ most words of $\T_k$ are shorter than the average length by an
exponentially large factor (Section~\ref{sec:lower}). Many short words in the tree give many smooth words. The
exact exponent is $1+d$, where the sum of $(\abs w+2)^{-d}$ over $w\in\T_k$ has exponential growth rate zero. For the exact order we
write the recursion with nonnegative matrices and show that the sums in
Theorem~\ref{thm:order}(a) at $s=d$ are bounded from above and below. This allows us to count the vertices at
which the length first exceeds $n$ (Section~\ref{sec:order}).

\section{The tree and the estimate of Cassaigne and Henry}\label{sec:tree}

This section is due to Cassaigne and Henry, who extend work of Weakley over $\{1,2\}$. For
example, over $\{1,3\}$ we have $P_1(\eps)=31$ and $P_1(31)=311131$. The following facts hold for all
$q\in A$ and all words $w$.
\begin{itemize}
\item $\abs{P_q(w)}=2a+\Sigma w$, where $\Sigma w$ is the sum of the letters of $w$. This does not
  depend on $q$.
\item $D(P_q(w))=w$, because the two end runs have length $a$ and are cut.
\item So $P_q(w)$ determines both $q$, its last letter, and $w$.
\end{itemize}
Let $\T$ be the infinite binary tree with root $\eps$ in which $w$ has the two children $P_a(w)$
and $P_b(w)$ \cite[Definition~3.10]{CH}. (In~\cite{CH} the index is the first letter; the pair of
children is the same.) Its generation $k$ is $\T_k$, and by the third fact it consists of $2^k$
different words. For $n\ge0$ let
\[
  G(n)=\#\{w\in\T:\abs w<n\},\qquad
  \Pi(n)=\sum_{w\in\T}\max(0,n-\abs w-1)=\sum_{1\le j<n}G(j).
\]
The next statement is quoted, not proved. It is the only outside result used in this paper.

\begin{proposition}[Cassaigne and Henry {\cite[Proposition~3.13]{CH}}]\label{prop:CH}
Over every alphabet $\{a,b\}$ and for every $n\ge0$,
\begin{equation}\label{eq:CH}
  1+n+\Pi(n)\le p(n)\le1+n+3\,\Pi(n).
\end{equation}
\end{proposition}

\begin{lemma}\label{lem:Gtop}
Let $s>0$. If $G(n)\asymp n^s$ for large $n$, then $p(n)\asymp n^{1+s}$ for $n\ge1$.
\end{lemma}

\begin{proof}
The function $G$ is nondecreasing, so $\Pi(n)\le nG(n)$. The terms with $j\ge n/2$ give
$\Pi(n)\ge\frac{n-1}2\,G(\ceil{n/2})$. So $\Pi(n)\asymp n^{1+s}$ for large $n$, and
\eqref{eq:CH} gives the claim for large $n$. For the finitely many other $n\ge1$ it holds because
$p(n)\ge1$.
\end{proof}

So everything below is about the lengths of the words in $\T$.

\section{The length recursion over odd letters}\label{sec:recursion}

From here on $a<b$ are odd. Put $\delta=(b-a)/2\ge1$. Let $v_1,v_2,\ldots\in A$ and
\[
  w_0=\eps,\quad w_k=P_{v_k}(w_{k-1}),\quad \ell_k=\abs{w_k},\quad
  \eps_k=\begin{cases}+1&\text{if }v_k=b,\\-1&\text{if }v_k=a.\end{cases}
\]

\begin{lemma}\label{lem:recursion}
For every $k\ge2$,
\[
  \ell_{k+1}=m\ell_k+2a-\eps_k\eps_{k-1}\,\delta^2(\ell_{k-2}+2).
\]
\end{lemma}

\begin{proof}
All $\ell_k$ are even: $\ell_0=0$, and $\ell_{k+1}$ is $2a$ plus a sum of $\ell_k$ odd
letters. For a word $v$ of even length with letters $x_1,x_2,\dots,x_{\abs v}$, \emph{read from
the right}, let
\[
  S(v)=x_1-x_2+x_3-\dots-x_{\abs v}.
\]
Write $\bar q$ for the letter other than $q$, and put $\eps(b)=1$, $\eps(a)=-1$.

\emph{Step 1. If $\abs v$ is even, then
$\Sigma P_q(v)=m\,\abs{P_q(v)}-\eps(q)\,\delta\,S(v)$.} From the right, $P_q(v)$ has the run
$q^a$, then runs of lengths $x_1,x_2,\dots,x_{\abs v}$ with the letters $\bar q,q,\bar
q,\dots,q$, and then the run $\bar q^{\,a}$. So the number of letters $q$ minus the number of
letters $\bar q$ is $a-x_1+x_2-\dots+x_{\abs v}-a=-S(v)$. A word with $B$ letters $b$ and $B'$
letters $a$ has the sum $m(B+B')+\delta(B-B')$, and here $B-B'=-\eps(q)S(v)$.

\emph{Step 2. If $\abs u$ is even, then $S(P_q(u))=(\abs u+2)\,\delta\,\eps(q)$.} Number the
$\abs u+2$ runs of $P_q(u)$ from the right by $j=0,1,\dots,\abs u+1$. All of them have odd length.
So run $j$ begins, from the right, at a place congruent to $j+1$ modulo $2$. In $S$ the letters
of one run have alternating signs. Since their number is odd, the run contributes its letter once,
with the sign of its starting place, which is $(-1)^j$. Run $j$ has the letter $q$ for even $j$
and $\bar q$ for odd $j$. Hence $S(P_q(u))=\frac{\abs u+2}2(q-\bar q)$, and
$q-\bar q=2\delta\eps(q)$.

\emph{Step 3.} We have $\ell_{k+1}=2a+\Sigma w_k$ and $w_k=P_{v_k}(w_{k-1})$, so Step~1 with
$v=w_{k-1}$ gives $\ell_{k+1}=2a+m\ell_k-\eps_k\delta S(w_{k-1})$. As $k\ge2$, we have
$w_{k-1}=P_{v_{k-1}}(w_{k-2})$, and Step~2 gives
$S(w_{k-1})=(\ell_{k-2}+2)\,\delta\,\eps_{k-1}$.
\end{proof}

In~\cite{CH} the shortest words of a generation are found from a matrix whose characteristic
polynomial contains the factor $X^3-mX^2+\delta^2$ (compare Theorem~1.32(iii) there). This
corresponds to Lemma~\ref{lem:recursion} with a constant sign. If $a$ and $b$ are even, then every run
of $P_q(u)$ has even length, so $S(P_q(u))=0$ and all words of a generation have the same
length~\cite[Remark~4.5]{CH}.

\section{Proof of Theorem \ref{thm:lower}}\label{sec:lower}

\emph{The law.} The only probability used is this: $v_1,v_2,\dots$ are independent, and each is
$a$ or $b$ with probability $1/2$. For fixed $k$ this is the uniform law on the $2^k$ words of
$\T_k$. So an event about $w_k$ of probability at least $1/2$ is a statement about at least $2^{k-1}$ of
these words.

\emph{A product form.} Let $N_k=\ell_k+c$. Since $mc=2a+c$, Lemma~\ref{lem:recursion} becomes
\begin{equation}\label{eq:product}
  N_{k+1}=m\,N_k\,(1-\eps_k\eps_{k-1}\kappa_k),\qquad
  \kappa_k=\frac{\delta^2(\ell_{k-2}+2)}{mN_k},\qquad k\ge2.
\end{equation}
By Section~\ref{sec:tree}, $\ell_k$ does not depend on $v_k$. So $N_k$, $\kappa_k$ and
$\eps_{k-1}$ are functions of $v_1,\dots,v_{k-1}$, and given these letters $\eps_k\eps_{k-1}$ is
$+1$ or $-1$ with probability $1/2$ each.

\emph{Bounds for $\kappa_k$.} Both signs occur in~\eqref{eq:product} with the same $N_k$ and
$\kappa_k$, and $N_{k+1}>0$ for both. So $\kappa_k<1$. Next,
$\ell_{j+1}+2\le2a+b\ell_j+2\le(b+1)(\ell_j+2)$ for every $j$. Also $c\le2$, because
$m-1=(a+b-2)/2\ge a$ when $b\ge a+2$. So $N_k\le\ell_k+2\le(b+1)^2(\ell_{k-2}+2)$, and
\[
  \kappa_k\ge\frac{\delta^2}{m(b+1)^2}=\kappa_0>0.
\]

\emph{Square roots.} For $0\le x\le1$ we have
$\bigl(\frac12(\sqrt{1+x}+\sqrt{1-x})\bigr)^2=\frac12\bigl(1+\sqrt{1-x^2}\bigr)$, which decreases in
$x$. By~\eqref{eq:product}, for $k\ge2$,
\[
  E\bigl[\sqrt{N_{k+1}}\,\big|\,v_1,\dots,v_{k-1}\bigr]
  =\sqrt{mN_k}\cdot\tfrac12\bigl(\sqrt{1+\kappa_k}+\sqrt{1-\kappa_k}\bigr)\le\sqrt{\theta N_k}.
\]
The number $N_2$ is a constant: $\ell_2=2a+a(a+b)$, so $N_2=2a+2am+c=cm^2$. Hence
$E\sqrt{N_k}\le\sqrt{N_2}\,\theta^{(k-2)/2}$ for every $k\ge2$.

\emph{Many short words.} By Markov's inequality, $\sqrt{N_k}\le2\sqrt{N_2}\,\theta^{(k-2)/2}$ with
probability at least $1/2$. So for every $k\ge2$,
\begin{equation}\label{eq:short}
  \text{at least }2^{k-1}\text{ words }w\in\T_k\text{ satisfy }\abs w+c\le4N_2\theta^{k-2}.
\end{equation}

\emph{The exponent.} Since $0<\kappa_0<1$ we have $m/2<\theta<m$, and $m\ge2$ for two
different odd letters. So $\theta>1$ and $t=\log2/\log\theta>\log2/\log m=\Delta=\rho-1$.

\emph{Counting.} Let $n\ge8N_2$, and let $k\ge2$ be the largest integer with
$8N_2\theta^{k-2}\le n$. Each word $w$ in~\eqref{eq:short} has $\abs w<n/2$, so
$n-\abs w-1>n/2-1\ge n/4$; note that $n\ge8N_2\ge4$. By the left inequality in~\eqref{eq:CH},
$p(n)\ge2^{k-1}n/4$. By the choice of $k$, $\theta^{k-1}>n/(8N_2)$, so
$2^{k-1}=\theta^{t(k-1)}>(n/(8N_2))^t$. Together,
\[
  p(n)\ge\frac{n^{1+t}}{4(8N_2)^t}=C\,n^{1+t}.
\]
If $1\le n<8N_2$, then \eqref{eq:CH} gives $p(n)\ge1+n$, which is larger than
$\frac n4\bigl(\frac n{8N_2}\bigr)^t$. This proves the bound for every $n\ge1$, and
$p(n)/n^\rho\ge C\,n^{1+t-\rho}\to\infty$.

\emph{The alphabet $\{1,3\}$.} Here $m=2$, $\delta=1$, $c=2$, $N_0,N_1,N_2=2,4,8$, and
$\ell_{k-2}+2=N_{k-2}$. So \eqref{eq:product} reads $N_{k+1}=2N_k\pm N_{k-2}$ with independent
fair signs. The ratios $x_k=N_k/N_{k-1}$ satisfy $x_1=x_2=2$ and $x_{k+1}=2\pm1/(x_kx_{k-1})$ for $k\ge2$. If
$x_k,x_{k-1}\ge3/2$, then $1/(x_kx_{k-1})\le4/9$ and $14/9\le x_{k+1}\le22/9$. By induction
$3/2\le x_k\le22/9$ for all $k\ge1$, so $\kappa_k=1/(2x_kx_{k-1})\ge81/968$. The argument above
therefore holds with
\[
  \theta=1+\sqrt{1-(81/968)^2}<1.9965,
\]
for which $t>1.0025$. (Squaring gives $\theta<3993/2000$, and $(3993/2000)^{401}<2^{400}$.) Let $n\ge64=8N_2$ and let $k$ be as before. The words in~\eqref{eq:short} have
$\abs w\le n/2-2$, so
\[
  p(n)\ge2^{k-1}\cdot\frac n2\ge\frac n2\Bigl(\frac n{64}\Bigr)^{1.0025},
\]
and $2\cdot64^{1.0025}<130$, since $64^{401}<65^{400}$. For $1\le n<64$ we have $p(n)>n>n^{2.0025}/130$, because
$n^{1.0025}<130$. \qed

\section{Proof of Theorem \ref{thm:order}}\label{sec:order}

\subsection{A recursion with nonnegative terms}
We keep $v_1,v_2,\ldots$ and $w_k$ from Section~\ref{sec:recursion} and put $Z_k=\abs{w_k}+2$.
For $k\ge2$ let $e_k=1$ if $v_k\ne v_{k-1}$, and $e_k=0$ otherwise. Then
$\eps_k\eps_{k-1}=1-2e_k$, and Lemma~\ref{lem:recursion} gives
\begin{equation}\label{eq:Z}
\begin{gathered}
  Z_0=2,\qquad Z_1=2(a+1),\qquad Z_2=2(a+1)+2am,\\
  Z_{j+1}=mZ_j-\delta^2Z_{j-2}-2(\delta-1)+2\delta^2e_jZ_{j-2}\qquad(j\ge2).
\end{gathered}
\end{equation}
So for $k\ge2$ the number $Z_k$ is determined by the \emph{sign word} $e_2\cdots e_{k-1}$ of length $k-2$. Each
sign word of length $k-2$ comes from exactly four strings $v_1\cdots v_k$, since $v_1$ and $v_k$
are free.

\begin{lemma}[growth]\label{lem:growth}
Let $\Lambda=1+\frac1{b+1}$. Then $\Lambda Z_j\le Z_{j+1}\le bZ_j$ for all $j\ge0$.
\end{lemma}

\begin{proof}
We have $Z_{j+1}=2a+2+\Sigma w_j\le2b+b\abs{w_j}=bZ_j$. For the lower bound let $\beta$ be the number
of letters $b$ in $w_j$. No run of $w_j$ is longer than $b$, so any $b+1$ consecutive letters of
$w_j$ contain a $b$, and $\beta\ge\max\bigl(0,\frac{\abs{w_j}}{b+1}-1\bigr)$. Hence
\[
  Z_{j+1}-Z_j=2a+(a-1)\abs{w_j}+(b-a)\beta\ge2+\frac{\abs{w_j}}{b+1}-1
  =1+\frac{\abs{w_j}}{b+1}\ge\frac{Z_j}{b+1}.\qedhere
\]
\end{proof}

Now we choose constants. If $a=1$, let $r=\delta$; then $m-r=1$ and $r^2(m-r)=\delta^2$. If $a>1$, the function
$x^2(m-x)$ equals $a\delta^2>\delta^2$ at $x=\delta$ and $0$ at $x=m$, so we can choose
$r\in(\delta,m)$ with $r^2(m-r)=\delta^2$. In both cases put
$\eta=m-r=\delta^2/r^2\in(0,1]$. Let $C_0=2(\delta-1)/(r-1)$ if $r>1$, and $C_0=2$ if $r=1$; in
the second case $\delta=1$ and $A=\{1,3\}$. So $0\le C_0\le2$ and $(r-1)C_0=2(\delta-1)$. Put
\[
  H_j=Z_{j+1}-\eta Z_j-r\eta Z_{j-1}-C_0,\qquad j\ge1.
\]
By~\eqref{eq:Z}, and since $\eta+r=m$ and $r^2\eta=\delta^2$,
\begin{equation}\label{eq:H}
  H_j-rH_{j-1}=Z_{j+1}-mZ_j+\delta^2Z_{j-2}+(r-1)C_0=2\delta^2e_jZ_{j-2}\qquad(j\ge2).
\end{equation}
If $a=1$, then $\eta=1$, $C_0=2$ and $H_1=(Z_2-Z_1)-2\delta-2=2m-2\delta-2=0$. If $a>1$, then
$H_1\ge2am-2\delta-2>0$, because $\eta\le1$ and $r\eta=\delta^2/r\le\delta$. So $H_j\ge0$ for
all $j\ge1$.

\subsection{Matrices}
Let $V_j=(Z_j,Z_{j-1},Z_{j-2},H_{j-1})$ for $j\ge2$, and $\va=V_2$. For $e\in\{0,1\}$ let $B_e$ be the
nonnegative matrix with
\[
  B_e(x,y,z,h)=\bigl(\eta x+r\eta y+rh+2\delta^2ez,\ x,\ y,\ rh+2\delta^2ez\bigr).
\]
By~\eqref{eq:H}, $V_{j+1}=B_{e_j}V_j+(C_0,0,0,0)$. For a sign word $u=u_1\cdots u_l$ let
$B_u=B_{u_l}\cdots B_{u_1}$. Let $R_u$ be the sum of the coordinates of $B_u\va$, and let
$Q_u$ be the sum of the entries of $B_u$. Inequalities between vectors are meant coordinate by
coordinate. Constants depend only on the alphabet, unless we say otherwise.

\emph{Comparison of $B_u\va$ and $V_{l+2}$.} The first coordinate of $B_{e_j}V_j$ is
$Z_{j+1}-C_0$, so
\[
  B_{e_j}V_j\le V_{j+1}\le\Bigl(1+\frac{C_0}{Z_{j+1}-C_0}\Bigr)B_{e_j}V_j.
\]
As $Z_j\ge4$ for $j\ge1$ and $C_0\le2$, we have $C_0/(Z_j-C_0)\le4/Z_j\le2\Lambda^{-j}$. So the
product of all these factors is at most a constant $K$. Since the matrices are nonnegative,
\begin{equation}\label{eq:compare}
  B_u\va\le V_{l+2}\le K\,B_u\va
  \qquad\text{along the sign word }u=e_2\cdots e_{l+1}\text{ of length }l.
\end{equation}
All coordinates of $V_j$ are at most $Z_j$, and the first three are at least $b^{-2}Z_j$. So
$R_u\asymp Z_{l+2}$, and the first three coordinates of $B_u\va$ are at least a constant times
$R_u$.

\emph{The fourth coordinate for $a>1$.} We show that it is also at least a constant times $R_u$. Here $\eta<1$, so $r>m-1\ge3$ and $2\eta/r<1$. Choose a
constant $N$ with $rZ_1\le NH_1$, $Z_2\le NH_1$ and $(1-2\eta/r)N\ge1+C_0/H_1$. We show
$Z_{j+1}\le NH_j$ by induction on $j$. For $j=1$ it is assumed. Let $j\ge2$. By~\eqref{eq:H},
$H_j\ge rH_{j-1}$, and so $H_j\ge H_1$. By induction $Z_j\le NH_{j-1}\le\frac NrH_j$. Moreover
$Z_{j-1}\le\frac NrH_{j-1}$: for $j=2$ by the choice of $N$, and for $j\ge3$ by induction
and $H_{j-2}\le H_{j-1}/r$. Hence $r\eta Z_{j-1}\le\eta NH_{j-1}\le\frac{\eta N}rH_j$, and
\[
  Z_{j+1}=H_j+\eta Z_j+r\eta Z_{j-1}+C_0
  \le\Bigl(1+\frac{2\eta N}r+\frac{C_0}{H_1}\Bigr)H_j\le NH_j .
\]
With~\eqref{eq:compare} this gives the claim.

\emph{Products.} If $a=1$, no bound for the fourth coordinate is needed, because the fourth coordinate of $\va$ is
$H_1=0$. So in all cases there is a constant $c'>0$ with $B_u\va\ge c'R_u\va$ for every sign word
$u$. Apply $B_v$ and add the coordinates. For sign words $u,v$, where $uv$ means first $u$ and
then $v$,
\begin{equation}\label{eq:mult}
  c'R_uR_v\le R_{uv}\le R_uQ_v,\qquad Q_{uv}\le Q_uQ_v .
\end{equation}

\begin{remark}\label{rem:two}
The upper bound for $R_{uv}$ is not symmetric, and we cannot replace $Q_v$ by a constant times
$R_v$. Over $\{1,7\}$, for the word $0^l$ of $l$ zeros, $Q$ is at least $r^l=3^l$, while $R$ grows only
like $((1+\sqrt{13})/2)^l$, since $H$ stays $0$ and $Z_{j+1}=Z_j+3Z_{j-1}+2$. This is why two
sums are needed below. The same two numbers, $3$ and $(1+\sqrt{13})/2$, occur in a preprint of Howe,
Huffman, Kohlmeyer and Kruer~\cite{HHKK}, as the letter averages of the two ergodic measures on one set of
smooth sequences over $\{1,7\}$. That paper classifies the invariant measures on such sets over odd alphabets and does not count smooth words.
\end{remark}

\subsection{The limit function: part (a)}
For $s\ge0$ let $U_l(s)=\sum R_u^{-s}$ over the $2^l$ sign words $u$ of length $l$.
By~\eqref{eq:mult}, $U_{i+j}(s)\le c'^{-s}U_i(s)U_j(s)$, so $\lim_l\frac1l\log U_l(s)$ exists by
subadditivity. It is finite, because $R_u\asymp Z_{l+2}\le2b^{l+2}$. By~\eqref{eq:compare} and
the four strings for each sign word,
\[
  U_l(s)\asymp\sum_{w\in\T_{l+2}}(\abs w+2)^{-s}\qquad\text{for fixed }s.
\]
So the limit $\varphi(s)$ in Theorem~\ref{thm:order}(a) exists, and it is the limit of
$\frac1l\log U_l(s)$. Clearly $\varphi(0)=\log2$. By Lemma~\ref{lem:growth},
$2\Lambda^k\le\abs w+2\le2b^k$ for $w\in\T_k$. So for $0\le s<s'$
\[
  (s'-s)\log\Lambda\le\varphi(s)-\varphi(s')\le(s'-s)\log b .
\]
Hence $\varphi$ is continuous and strictly decreasing, and it tends to $-\infty$. This proves (a).

\subsection{The two sums at the exponent \texorpdfstring{$d$}{d}}
Put $U_l=U_l(d)$ and $J_l=\sum Q_u^{-d}$, summed over the sign words $u$ of length $l$.

\begin{lemma}\label{lem:sums}
$U_l\asymp1$ and $J_l\asymp1$ for $l\ge0$.
\end{lemma}

\begin{proof}
\emph{$U_l\ge c_0$ for a constant $c_0>0$.} If $c'^{-d}U_l<1$ for some $l\ge1$, then
$U_{i+j}\le c'^{-d}U_iU_j$ would give $\varphi(d)<0$.

\emph{$J_l\le1$.} By~\eqref{eq:mult}, $J_{i+j}\ge J_iJ_j$, so the exponential rate of $J_l$ is
$\sup_{l\ge1}\frac1l\log J_l$. Let $\abs\va$ be the sum of the coordinates of $\va$. As
$R_u\le\abs\va\,Q_u$, we have $J_l\le\abs\va^dU_l$, and $U_l$ has rate $\varphi(d)=0$. So $J_l\le1$ for $l\ge1$, and
$J_0=4^{-d}<1$.

\emph{$U_l$ is bounded above.} After $i$ zeros the first three coordinates of $B_{0^i}\va$ are at
least a constant times $\Lambda^i$. One application of $B_1$ makes all four coordinates that
large, the fourth through the term $2\delta^2z$. So $B_1B_{0^i}\va\ge c_1\Lambda^i(1,1,1,1)$ with a constant $c_1>0$, and
hence $R_{0^i1v}\ge c_1\Lambda^iQ_v$ for every sign word $v$. Also $R_{0^l}\ge c_1\Lambda^l$, if
$c_1$ is small enough. Split the sign words of length $l$ by the place of the first $1$:
\begin{equation}\label{eq:split}
  U_l\le c_1^{-d}\Bigl(\Lambda^{-ld}+\sum_{0\le i<l}\Lambda^{-id}J_{l-1-i}\Bigr).
\end{equation}
As $J_j\le1$ for all $j$, the right side is bounded.

\emph{$J_l$ is bounded below.} Choose $M\ge1$ such that for all $l\ge M$ the first term
of~\eqref{eq:split} and the terms with $i\ge M$, with the factor $c_1^{-d}$, together are at most $c_0/2$. Let $l\ge M$. Then the
terms with $i<M$ add up to at least $c_0/2$. So some $J_{l-j}$ with $1\le j\le M$ is at least
a constant $c_2>0$ that does not depend on $l$. Hence
$J_l\ge J_{l-j}J_j\ge c_2\min_{1\le i\le M}J_i$. The finitely many $J_l$ with $l<M$ are positive.
\end{proof}

\subsection{Counting: parts (b) and (c)}
Give each sign word $u$ of length $l$ the auxiliary weight $R_u^{-d}$. The total weight is
$U_l\asymp1$. Let $u$ be a sign word of length $j\le l$. By~\eqref{eq:mult}, the words of length
$l$ that begin with $u$ have total weight between $R_u^{-d}J_{l-j}$ and
$c'^{-d}R_u^{-d}U_{l-j}$. By Lemma~\ref{lem:sums} and~\eqref{eq:compare} this is
$\asymp R_u^{-d}\asymp Z_{j+2}^{-d}$, uniformly in $u$ and $l$.

Let $n>Z_2$. In the binary tree of sign words call $u=e_2\cdots e_{j+1}$ a \emph{leaf} if
$Z_{j+2}\ge n+2$ for the first time along $u$. By Lemma~\ref{lem:growth}, $Z$ increases at each step by
a factor between $\Lambda$ and $b$. So the depth of the leaves is bounded for given $n$, and
$n+2\le Z_{j+2}<b(n+2)$ at a leaf. For $l$ at least this depth, the leaves divide the sign words of
length $l$ into classes of weight $\asymp n^{-d}$, and the total weight is $\asymp1$. So the
number $L(n)$ of leaves satisfies $L(n)\asymp n^d$. From here on we count without weights.

The interior vertices are the sign words $e_2\cdots e_{j+1}$ with $\abs{w_{j+2}}<n$, and there is
one fewer of them than there are leaves. Each corresponds to four words of $\T$. Generations $0$
and $1$ of $\T$ add $1+2$ words. So
\[
  G(n)=3+4(L(n)-1)=4L(n)-1\qquad\text{for }n>Z_2 .
\]
Hence $G(n)\asymp n^d$ for large $n$, and $p(n)\asymp n^{1+d}$ by Lemma~\ref{lem:Gtop}. This is
part~(b). By Theorem~\ref{thm:lower}, $p(n)\ge C\,n^{1+t}$ for all $n\ge1$ with $t>\Delta$. So
$1+d\ge1+t>1+\Delta=\rho$, which is part~(c). \qed

\begin{remark}[numerical values]\label{rem:numbers}
Nothing in this remark is used above. The column ``proved'' of the table is the lower bound $1+t$ of
Theorem~\ref{thm:lower}, rounded down; for $\{1,3\}$ it uses the sharper value of $\theta$ from
Section~\ref{sec:lower}. The column ``numerical'' is an approximation in floating-point arithmetic, without
a proved error bound. It comes from the number $s$ at which the sums of $Z_k^{-s}$ over the
sign words of lengths $16$ and $17$ are equal. The last column is the upper bound for $1+d$
that follows from~\cite[Theorem~1.32(iii)]{CH}.
\begin{center}
\begin{tabular}{lllll}
alphabet & $\rho$ & proved: $1+d\ge$ & numerical: $1+d\approx$ & \cite{CH}: $1+d\le$\\ \hline
$\{1,3\}$ & $2$ & $2.0025$ & $2.0292$ & $2.441$\\
$\{1,5\}$ & $1.6309$ & $1.6311$ & $1.645$ & $2$\\
$\{1,7\}$ & $1.5$ & $1.5001$ & $1.507$ & $1.831$\\
$\{3,5\}$ & $1.5$ & $1.500004$ & $1.5001$ & $1.506$
\end{tabular}
\end{center}
\end{remark}

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} This paper is a rewritten version of a part of a note in the public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/relatives/odd-alphabet-complexity}. Version~1 of the note (first commit
\texttt{eb167f8}, 22 December 2026, 04:52 UTC) has Theorem~\ref{thm:lower} and so the failure of the
Conjecture over odd alphabets. Version~2 (commit \texttt{b3890d1}, 22 December 2026, 05:45 UTC)
added the exact order, Theorem~\ref{thm:order}. The statement and the proof of
Theorem~\ref{thm:lower} did not change. Since then only the wording of one sentence on earlier
work has changed. Version~2 also has two theorems on
arbitrary two-letter alphabets, which are not part of this paper. The folder has programs that test
the recursion and the inequalities on small cases and compute the numerical values; no proof depends on
them.

\emph{Use of AI.} The result was discovered with AI research tools, directed by the author. The text of
this paper was written mainly by AI tools.

\emph{Checks.} The status paragraph of the note calls the results proved, using the inequality of
Proposition~\ref{prop:CH}. It reports the following checks. Theorem~\ref{thm:lower} and its proof were checked by
two independent referees. Theorem~\ref{thm:order} was checked by an independent referee on an
earlier write-up, who found no gap. Another referee then checked the text of version~2 line by line, found no
gap, and asked for small repairs, which were applied. All these referees were AI systems, not people. These
checks concern the note. A separate AI referee then checked the present text, found no gap in the proofs, and
pointed out the earlier result of He, which is now cited in the introduction.
No person has checked the proof line by line, and there has been no peer review by a journal.
The author has read the abstract and the introduction, and relies on the formal proof described below for the details.

\emph{Formal proof.} Both theorems have a complete Lean~4 proof. It includes a proof of the
inequality~\eqref{eq:CH} of Cassaigne and Henry, written for this purpose
(\texttt{ch} in \path{OaCH.lean}); the result is theirs. The files are in the folder \path{lean} of the repository.
Theorem~\ref{thm:order} is \texttt{pressure} and \texttt{d\_gt} in \path{OaOrd.lean} and \texttt{theorem\_three} in
\path{OaCH.lean}. Theorem~\ref{thm:lower} and its consequences are \texttt{theorem\_one}, \texttt{theorem\_one\_ratio},
\texttt{theorem\_one\_not\_O} and \texttt{theorem\_one\_three} in \path{OaCH.lean}. The proofs use only Lean's three
standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The Lean files were written with AI tools too.


\begin{thebibliography}{99}

\bibitem{CH} J. Cassaigne, R. Henry, \emph{The complexity of smooth words over binary alphabets},
European J. Combin. \textbf{141} (2027), 104493; arXiv:2603.10733. Numbers refer to arXiv
version~7 (23 December 2026) unless another version is named.

\bibitem{CH2} J. Cassaigne, R. Henry, \emph{Smooth sequences over two letters of same parity},
preprint, 2026, arXiv:2611.38850v2.

\bibitem{Correia} T. Correia, \emph{An upper factor-complexity exponent within $0.00000002$ of $\log(3)/\log(3/2)$ for smooth
binary words}, public record, 8 December 2026, \href{https://doi.org/10.5281/zenodo.24974212}{doi:10.5281/zenodo.24974212}.

\bibitem{Dekking} F. M. Dekking, \emph{On the structure of self-generating sequences}, S\'eminaire de
th\'eorie des nombres de Bordeaux (1980--1981), 1981, 1--6.

\bibitem{DeLeo} R. De Leo, \emph{Exponential growth of norms in semigroups of linear automorphisms and
Hausdorff dimension of self-projective IFS}, preprint, 2012, arXiv:1204.0250v1.

\bibitem{FL} D.-J. Feng, K.-S. Lau, \emph{The pressure function for products of non-negative
matrices}, preprint, 2002, arXiv:math/0205028v1.

\bibitem{He} Z. He, \emph{Persistent length fluctuations refute the three-halves smooth-word bound}, public record,
10 December 2026, \href{https://doi.org/10.5281/zenodo.25034266}{doi:10.5281/zenodo.25034266} (record since removed; the abstract is in the DataCite entry).

\bibitem{Henry} R. Henry, \emph{Complexity and minimality for substitutions and smooth words}, PhD
thesis, Aix-Marseille Universit\'e, 2026, HAL tel-05785290.

\bibitem{HHKK} W. Howe, G. Huffman, J. Kohlmeyer, L. Kruer, \emph{An ergodic classification of smooth
type subshifts over odd two-letter alphabets}, preprint, 7 November 2026, hexagon:2611.00313v1.

\bibitem{Sing} B. Sing, \emph{More Kolakoski sequences}, Integers \textbf{11B} (2011), Paper A14;
arXiv:1009.4061.

\bibitem{Weakley} W. D. Weakley, \emph{On the number of $C^\infty$-words of each length},
J. Combin. Theory Ser. A \textbf{51} (1989), no.~1, 55--62.

\end{thebibliography}
\end{document}